\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem}
\usepackage{lmodern,microtype,xcolor,fancyhdr}
\definecolor{ink}{RGB}{23,57,79}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdfdisplaydoctitle=true]{hyperref}
\usepackage{longtable,booktabs,array,calc,graphicx}
\usepackage[T1]{fontenc}
\usepackage{fancyvrb}

\newsavebox{\formula}
\newcommand{\fitmath}[1]{\sbox{\formula}{$\displaystyle #1$}\ifdim\wd\formula>\linewidth\resizebox{\linewidth}{!}{\usebox{\formula}}\else\usebox{\formula}\fi}
\newcommand{\paperTitle}{No finite real order attains the Grothendieck constant}
\newcommand{\shortTitle}{Real Grothendieck constants}
\newcommand{\plainTitle}{No finite real order attains the Grothendieck constant}
\newcommand{\paperVersion}{1}

\colorlet{green}{ink}\colorlet{lake}{ink}\colorlet{navy}{ink}
\newcommand{\sectiontitle}[1]{\subsection*{#1}}

\pdftrailerid{}
\hypersetup{pdftitle={\plainTitle},pdfauthor={},
  pdfsubject={Mathematics preprint, version \paperVersion}}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\cF}{\mathcal F}
\newcommand{\cC}{\mathcal C}
\newcommand{\cI}{\mathcal I}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\supp}{\operatorname{supp}}
\newtheorem{lemma}{Lemma}
\begin{document}
\thispagestyle{plain}
{\small\scshape\color{ink} Research preprint\enspace\textbar\enspace v\paperVersion\par}
\vspace{2mm}
{\LARGE\bfseries\raggedright\color{ink} \paperTitle\par}
\vspace{1mm}
\hrule
\vspace{4mm}

\textbf{Abstract.}
For every finite vector dimension $d$, the real Grothendieck constant
of order $d$ is strictly smaller than the unrestricted constant.
Equality would give a rotation-invariant operator on the sphere and
a pair of Gaussian signs saturating its scalar bound. We control
changes of sign under Gaussian noise to obtain Fourier restrictions
on the positive and negative parts of the response. These force one
sign to depend on a single Gaussian coordinate, contrary to a
one-dimensional integral inequality.

\sectiontitle{1. The finite-order question}

For a nonzero real rectangular matrix $A$ of finite size, write
\[
 B(A)=\max_{\epsilon_i,\delta_j\in\{-1,1\}}
          \sum_{i,j} A_{ij}\epsilon_i\delta_j,\qquad
 V_d(A)=\max_{x_i,y_j\in S^{d-1}}\sum_{i,j} A_{ij}\ip{x_i}{y_j}.
\]
Set $K(d)=\sup_{A\ne0}V_d(A)/B(A)$ and $K=\sup_{d\ge1} K(d)$.
Grothendieck's inequality gives $K<\infty$.

\textbf{Theorem.} For every positive integer $d$ one has $K(d)<K$.

Brunner et al.\ \cite[p.~4]{Br} proposed this strict inequality as
a sufficient condition for binary dimension witnesses. Bri\"et,
Buhrman and Toner \cite[pp.~1--2]{BBT} proved the witness assertion
by comparing different vector dimensions in the numerator and
denominator. Here the denominator always uses signs, and the matrix
sizes may increase without bound even at fixed $d$. Whether
$K(d)<K(d+1)$ holds at every step is a stronger question.

The recent \href{https://hexagonmath.org/pdf/2612.09267v1\#page=2}
{\emph{A bounded-degree gap for the real Grothendieck constant},
Hexagon 2612.09267v1, pp.~2--3} also uses Fourier analysis on finite
sections. Its degree bound concerns the support graph of the matrix.
Here we allow all such graphs and fix the dimension of the vectors.

We put $\lambda=1/K$. The two results of Braverman, Makarychev,
Makarychev and Naor \cite[Theorems 1.1 and 1.3]{BMMN} used below are
\begin{equation}\label{eq:gap}
 \lambda>\kappa:=\frac{2\log(1+\sqrt{2})}{\pi},
 \qquad
 \int_{\R^2}a(x)b(y)e^{-(x^2+y^2)/2}\sin(xy)\,dx\,dy
 \le 2\sqrt{2}\log(1+\sqrt{2})
\end{equation}
for measurable signs $a,b$. The integral bound extends to real
functions of modulus at most one, by averaging independent random
thresholds uniform on $[-1,1]$.

Assume for a contradiction that $K(d)=K$. The matrix with rows
$(1,1)$ and $(1,-1)$ gives $K\ge\sqrt{2}$ by taking two orthogonal
unit column vectors and the normalized sum and difference as row
vectors. Thus $d\ge2$ since $K(1)=1$.

\sectiontitle{2. A sharp operator on the sphere}

Choose matrices $A_l$ with $V_d(A_l)=1$ and $B(A_l)\to\lambda$,
and maximizing vectors $u_i,v_j$ for each $l$. Use invariant
probability measure on the sphere and Haar probability on $O(d)$.
Define $T_l$ on real $L^2(S^{d-1})$ by
\[
 \ip{F}{T_lG}=\frac12\E_U\sum_{i,j}(A_l)_{ij}
   \big[F(Uu_i)G(Uv_j)+F(Uv_j)G(Uu_i)\big].
\]
The form is bounded in absolute value by $B(A_l)$ for
$|F|,|G|\le1$, by convexity. On $L^2$ its norm is at most $KB(A_l)$.
Indeed, the functions of $U$ in each summand are Hilbert vectors
with norms $\|F\|_2,\|G\|_2$, and the finitely many vectors concerned
span a finite-dimensional space.

By separability, a subsequence converges in the weak operator
topology to a self-adjoint contraction $T$ commuting with rotations.
The scalar bound is
\begin{equation}\label{eq:scalar}
 |\ip{F}{TG}|\le\lambda\qquad (|F|,|G|\le1).
\end{equation}
Write $M_j(v)=v^{\otimes j}$ and apply operators entrywise, summing
inner products over tensor entries. Then $\|M_j\|_2=1$ and
$\ip{M_1}{T_l M_1}=1$. Equality for the contraction $T$ gives
$TM_1=M_1$. Contracting any two slots of $M_j$ gives $M_{j-2}$,
so the degrees fixed entrywise by $T$ are closed under this operation.
There is a largest positive odd degree $k$ with $TM_k=M_k$.
Otherwise $T$ fixes all odd polynomials and by density all odd
$L^2$ functions, contradicting \eqref{eq:scalar} for the sign of a
linear coordinate. Set $\tau_j=\ip{M_j}{T M_j}$, so $|\tau_j|\le1$
and $\tau_k=1$.

\sectiontitle{3. Selecting an optimal Gaussian pair}

We use the graded Gaussian framework of Heilman, Jones and Malavolta
\cite[Section 3, Lemma 3.5(ii)]{HJM}. A short argument below derives
the required coefficient law directly from Jones's compactness theorem.
It will let us fix a single pair before taking any sections.

Let $X_s$ be independent standard normals with positive integer
grades $a_s$, with countably infinitely many variables of each
grade. Oddness means antisymmetry under
$X_s\mapsto (-1)^{a_s}X_s$ simultaneously. Write $P_j$ for orthogonal
projection onto the closed span of the normalized Hermite monomials
with multi-index $\alpha$ of finite support and total grade
$\sum_s a_s\alpha_s=j$. For two odd functions $f,g$ bounded in
modulus by one set
\[
 c_j=\ip{P_jf}{P_jg},\qquad H_c(z)=\sum_{j\ge1}c_jz^j.
\]
All even coefficients vanish and $\sum_j |c_j|\le1$ by Cauchy--Schwarz.
If $X,X'$ have independent coordinate pairs with respective Gaussian
correlations $t^{a_s}$, then $\E f(X)g(X')=H_c(t)$ for $-1\le t\le1$.
This follows from the Hermite generating function and $L^2$ approximation.

\begin{lemma}\label{lem:law}
The set $\cC$ of such coefficient sequences is compact for coordinatewise
convergence. There is a probability law on $\cC$ with
$\E c_j=\lambda\one_{\{j=1\}}$.
\end{lemma}
\begin{proof}
For a sequence of pairs, apply Jones \cite[Theorem 3.8 and Lemma A.4]{J}
to the countable family of all their Hermite projections. Each member
has fixed homogeneous grade and $L^2$ norm at most one. Along a
subsequence these projections converge jointly in law to $p_j,r_j$
in the respective grades on the graded product, with convergence of
all finite mixed moments. Summing second moments over finite sets gives
$\sum_j\|p_j\|_2^2,\sum_j\|r_j\|_2^2\le1$.

The limits $p=\sum p_j$, $r=\sum r_j$ in $L^2$ are odd and remain
bounded by one in modulus. Indeed, for $0<t<1$ Gaussian noise
averaging multiplies grade $j$ by $t^j$ and preserves the bound.
Its truncation through grade $M$ has $L^2$ error at most $t^{M+1}$.
The lower semicontinuity inequality for convergence in law, applied
to $(|x|-1)_+^2$, gives
\[
 \left\|\left(\left|\sum_{j\le M}t^jp_j\right|-1\right)_+\right\|_2
 \le t^{M+1}.
\]
Let $M\to\infty$ and then $t\uparrow1$ in $L^2$. The same holds for $r$.
Thus the limiting coefficients $\ip{p_j}{r_j}$ belong to $\cC$,
proving compactness in this metrizable topology.

In dimension $h$ approximate $x/\|x\|$ off zero by an odd Borel
map $u_h(x)$ to a finite subset of the unit sphere with uniform
error at most $1/h$. One can use a finite net on a Borel choice of
one point of each antipodal pair, then extend by oddness. On this
finite range the matrix $\lambda(\ip{u}{v})_{u,v}$ lies in the
convex hull of sign products. Otherwise a separating matrix would
violate $V_h(A)\le K B(A)$. Pull the corresponding random pair of
signs back by $u_h$, on $h$ grade-one variables, and take the odd
part on each side. Bilinearity and oddness of $u_h$ preserve the
expected product $\lambda\ip{u_h(x)}{u_h(y)}$.

For $t$-correlated standard Gaussian vectors the latter expectation,
now averaged over the vectors too, tends to $\lambda t$ by the law
of large numbers. Take a weak subsequential limit of the induced
laws on $\cC$. For $|t|<1$, $H_c(t)$ is continuous in $c$ by a
uniform tail estimate, so the limit law satisfies $\E H_c(t)=\lambda t$.
Comparing coefficients proves the lemma.
\end{proof}

Take independent standard Gaussian tensors $Y_s$ in the full real
tensor powers $(\R^d)^{\otimes b_s}$ with $b_s=k a_s$. Call the
tensor $Y_s$ a row. Define
\[
 X_s(v)=\ip{Y_s}{v^{\otimes b_s}},\qquad
 F(v)=f(X(v)),\quad G(v)=g(X(v)).
\]
At each $v$ we have the standard product law. Between sites $v,w$
the $s$th correlation is $(\ip{v}{w}^k)^{a_s}$.
For $0<t\le1$ let $f_t$ denote the noise average of $f$ with
correlations $t^{a_s}$. Then
\begin{equation}\label{eq:score}
 \E_Y\ip{f_t(X(\cdot))}{TG}
   =\sum_{j\ge1} t^j c_j\tau_{kj}.
\end{equation}
For $T_l$ this follows by the Haar formula and the preceding
correlation identity. Uniform operator bounds, absolute summability
and weak convergence give \eqref{eq:score}. Smoothing $g$ instead
gives the same score.

Let $D_t(c)=\lambda-\sum_jt^jc_j\tau_{kj}$. It is nonnegative by
\eqref{eq:scalar}. For the law in Lemma~\ref{lem:law},
$\E D_t=\lambda(1-t)$ and $\E H_c(i)=i\lambda$ by absolute
summability. With $t_l=1-2^{-l}$, $l\ge1$, it follows that some
$c\in\cC$ satisfies
\begin{equation}\label{eq:select}
 D_1(c)=0,\qquad \sum_l2^{3l/4}D_{t_l}(c)<\infty,\qquad
 \operatorname{Im} H_c(i)>\kappa .
\end{equation}
Indeed the first two properties hold almost surely, and the last
has positive probability by \eqref{eq:gap}.

We can take $f,g$ to be signs. For any realizing pair round each
member $h$ independently to $a(x)\operatorname{sign}(a(x)h(x)-s)$,
with $s$ uniform on $[-1,1]$ and $a(x)$ the sign of a grade-one
coordinate. The rounded functions are odd almost everywhere and
have mean $h(x)$ over $s$. Independence preserves every mixed
coefficient in expectation. Nonnegativity of $D_t$ and absolute
summability show as before that some rounded pair satisfies all of
\eqref{eq:select}. Fix it and use $c$ for its coefficients.

\sectiontitle{4. The response at a single point}

At $t=1$, \eqref{eq:score} and \eqref{eq:select} imply
$\ip{F}{TG}=\lambda$ almost surely, because each score is at most
$\lambda$. Optimizing the signs on each side separately shows
\begin{equation}\label{eq:saturation}
             TG=F|TG|,\qquad TF=G|TF|
\end{equation}
almost everywhere on the product of the arrays and the sphere.
For example $\int |TG|$ is at most $\lambda$ by \eqref{eq:scalar},
and the nonnegative difference $|TG|-F TG$ has integral zero.

\textbf{Point evaluation by equivariance.}
Put $e=e_1$. To avoid choosing point values of an $L^2$ output,
first define $R_l(Y)$ using the Haar formula for $(T_l G)(e)$.
For a term with first site $u$ and second site $v$, average
$g(X(Uv))$ over the rotations with $Uu=e$, using the invariant
probability on that coset. Include the transposed terms with the
same weights as in $T_l$. For the array transformation
$(\Gamma_U Y)_s=(U^\top)^{\otimes b_s}Y_s$ one has
$X(v;\Gamma_UY)=X(Uv;Y)$, so disintegrating Haar measure gives
\[
              R_l(\Gamma_UY)=(T_lG)(Ue)
\]
almost everywhere in $Y,U$.

The map $R\mapsto R(\Gamma_UY)$ is an isometry from array $L^2$ into
the joint space for $Y,U$ and hence has weakly closed range. The
right side converges weakly to $(TG)(Ue)$. Indeed, applying $T_l$
in the sphere variable converges weakly on the product space,
first on simple tensors and then by density and uniform boundedness.
Pullback by $U\mapsto Ue$ is isometric. We obtain a weak limit $R$
of $R_l$ with $R(\Gamma_UY)=(TG)(Ue)$. Thus, writing $X=X(e)$,
\begin{equation}\label{eq:R}
                       R=f(X)|R|,\qquad \E|R|=\lambda .
\end{equation}
This follows by the isometry from \eqref{eq:saturation} and the
average score. All arguments below through Section 6 apply also
with $f,g$ interchanged and with the corresponding response.

\textbf{Scaling.}
Dilate finitely many whole rows by a factor $s\ge1$. This can also
be done after any fixed orthogonal mixing of finitely many rows of
equal degree. The resulting measure $\gamma_s$ is equivalent to the
original Gaussian measure and still invariant under $\Gamma_U$.
Averaging the preceding response identities in $U$, using $|G|=1$,
gives
\begin{equation}\label{eq:scale}
       \int |R|^2\,d\gamma_s\le1,\qquad
       \int |R_l|^2\,d\gamma_s\le\|T_l\|^2 .
\end{equation}

We will use a consequence of \eqref{eq:scale} for $R$ and its
positive and negative parts $R^\pm=\max(\pm R,0)$. Split one row
into the scalar coordinate $x$ at $e$ and all its perpendicular
coordinates $z$, leaving the other rows fixed. On almost every
section where the function is polynomial in $z$, that polynomial
is constant. In fact, for fixed $x$ and other rows, the squared
Gaussian norm of a nonconstant polynomial evaluated at $sz$ grows
as a positive constant times $s^{2h}$, where $h\ge1$ is its degree.
The density of the dilated scalar $x$ relative to its original law
is at least $1/s$. Fatou's lemma, dilating just that whole row,
excludes a positive-measure family of such sections. Polynomiality
is measurable by testing the vanishing of all distributional derivatives
of some order on a countable dense family of smooth compactly supported
tests.

\textbf{Switches of sign.}
For independent fresh standard normal variables $N_s$ let
$X'_s=t^{a_s}X_s+\sqrt{1-t^{2a_s}}N_s$, $0<t<1$. We have
\begin{equation}\label{eq:switch}
 \E\big[|R|\one_{\{f(X)\ne f(X')\}}\big]=D_t(c)/2 .
\end{equation}
Indeed $\E[f(X')R]=\E[f_t(X)R]$ equals \eqref{eq:score} by the
isometry and equivariance. Now use \eqref{eq:R}.

For a fixed coordinate $s$, differentiating the Gaussian density
and using $\E N_s=0$ gives
\[
 |\partial_s f_t(X)|
 \le\frac{2t^{a_s}}{\sqrt{1-t^{2a_s}}}
       \E_N |N_s|\one_{\{f(X)\ne f(X')\}}.
\]
Here and below we use bounded Borel representatives. For any
finite set of coordinates one first integrates over the other
noise variables and then convolves in these coordinates, obtaining
smooth sections. H\"older's inequality under the weight $|R|$ gives
\begin{equation}\label{eq:cost}
 \E |R|\,|\partial_s f_t|
 \le\frac{2(3\lambda)^{1/4}}{\sqrt{1-t^2}}
       \big(D_t(c)/2\big)^{3/4}.
\end{equation}
Also $\E |R|\,|f_t-f|\le D_t(c)$. By \eqref{eq:select}, the bound
in \eqref{eq:cost} is $O(2^{-l/16})$ along $t=t_l$.
Both estimates are summable. For any finite block of rows, fixing
almost every choice of the remaining rows, we therefore have
\begin{equation}\label{eq:local}
 f_{t_l}R\longrightarrow |R|,\qquad
 R\,\partial_s f_{t_l}\longrightarrow0
 \quad\text{in }L^1_{\mathrm{loc}}
\end{equation}
in the Euclidean variables of the block, for each scalar coordinate
$s$ in it. This follows by Tonelli and the positive lower bound
for the finite Gaussian density on compact sets. There are only
countably many finite blocks.

\sectiontitle{5. Fourier restrictions on finite sections}

On a finite block of rows let $\mathcal Y$ be its Euclidean array
space, $E$ the real space with one coordinate per row, and
$L_v:\mathcal Y\to E$ the evaluation map at $v$. Write
\[
 y=L_e^*x+z,\qquad x\in E,\quad z\in Z=\ker L_e,
 \qquad (p,\omega)\in E\oplus Z
\]
for physical and dual coordinates, using the Fourier kernel
$e^{-i\ip{y}{\xi}}$. The other rows will be called the tail of
this block. Define
\[
             \cI=\bigcup_{\|v\|=1} L_v^* E .
\]
It is closed because $L_v^*$ is isometric and the sphere is compact.

\begin{lemma}\label{lem:fourier}
On almost every tail section, $R$ is tempered and its transform
is supported in $\cI$. Every polynomial vanishing on $\cI$
annihilates $\widehat R$ by multiplication. If the polynomial is
at most linear in $p$ collectively, it also annihilates the
transforms of $|R|$ and $R^\pm$.
\end{lemma}
\begin{proof}
Dilate the entire block in \eqref{eq:scale} and put $D=\dim\mathcal Y$.
The scaled density on $\{|y|\le s\}$ is at least a constant times
$s^{-D}$. Thus for $W=R$ or $R_l$,
\[
 \E_{\rm tail}\int_{|y|\le s}|W(y)|^2\,dy\le C s^D
 \qquad (s\ge1).
\]
Summing on dyadic shells gives a uniform bound for the expected
integral of $(1+|y|)^{-D-2}|W|^2$. In particular almost every
section is tempered.

With the tail fixed, $R_l$ is a superposition, against finite signed
measures, of bounded functions of $L_v y$. In coordinates along
$L_v^*E$ and its orthogonal complement each transform is a distribution
on the first subspace times a point mass at zero in the complementary
frequency variables. It has no normal derivatives. Hence both the
support assertion and the polynomial annihilation hold for $R_l$.

For any Schwartz test in $y$ we can pass to the limit after multiplying
by any bounded measurable tail function and integrating over the tail.
On bounded $y$ sets divide the test by the Gaussian density and use
weak $L^2$ convergence. The complement contributes uniformly little
by the weighted bound and Cauchy--Schwarz. This proves each testing
identity for almost every tail. Take countable dense test families
off the closed set $\cI$ for support, and in Schwartz space for
annihilation. For the polynomials it suffices to take bases in every
finite degree, also for the subspaces of degree at most one in $p$.

In physical variables each equation of the latter kind is
\[
        \left(D_0(\partial_z)+
        \sum_s \partial_{x_s}D_s(\partial_z)\right) R=0
\]
with constant coefficients, possibly complex. The smoothed sign
$f_{t_l}$ depends on the block only through $x$. Applying the same
operator to $f_{t_l}R$ leaves exactly
$\sum_s D_s(\partial_z)(R\partial_s f_{t_l})$. This tends to zero
in distributions by \eqref{eq:local}, which also identifies the limit
of $f_{t_l}R$ with $|R|$. Linearity gives the assertion for $R^\pm$.
\end{proof}

\textbf{Eliminating the perpendicular entries of higher-degree rows.}
A point of $\cI$ has row $s$ equal to a scalar times $v^{\otimes b_s}$,
with the same $v$ for every row. Index tensor entries by words on
$\{1,\ldots,d\}$, so $p_s$ is the all-$1$ entry. For $b_r\ge2$,
$l\ne1$, and every row $s$, we have the incidence equation
\begin{equation}\label{eq:inc}
 p_s\,\omega_{r,l\cdots l}
       =\omega_{r,1l\cdots l}\,\omega_{s,l1\cdots1}.
\end{equation}
A nonzero perpendicular component of row $r$ at a point of
$\supp\widehat R$ implies $\omega_{r,l\cdots l}\ne0$ for some $l\ne1$.
This uses the actual support in $\cI$ for $R$ alone.

On the open chart in $\omega$ where that denominator is nonzero,
\eqref{eq:inc} solves all $p_s=\beta_s(\omega)$ smoothly. By
Lemma~\ref{lem:fourier}, multiplication by $p_s-\beta_s(\omega)$
annihilates both transforms on the entire cylinder over the chart.
Writing $\beta=(\beta_s)_s$, partial inversion in $p$ gives
\[
 \cF_z R=e^{i\ip{\beta(\omega)}x}S(\omega),
 \qquad
 \cF_z |R|=e^{i\ip{\beta(\omega)}x}S'(\omega).
\]
Indeed, after removing the exponential all $x$ derivatives vanish.
One can first localize to a relatively compact subchart in $\omega$,
on which the multipliers and their derivatives grow at most
polynomially in $x$.

For almost every $x$ these are identities of distributions in the chart.
To see this, the weighted $L^2$ estimate makes the sections in $z$
tempered for almost every $x$ and gives locally integrable pairings
in $x$ against Schwartz tests. Test first on a countable dense set of
chart functions and then use continuity. Now \eqref{eq:R} gives
$S'=f(X(e))S$ for almost every $x$, after cancellation of the smooth
exponential on that section. If the section of $f$ takes both signs
on sets of positive measure, then $S=0$. Hence in that case every
perpendicular frequency in row $r$ vanishes on $\supp\widehat R$.

We record the support principle used to return to physical space.
If the Fourier support of a tempered distribution lies in the plane
$\xi_j=0$, then some power of $\xi_j$ annihilates its transform.
Indeed, take the power larger than the distribution order and multiply
a compact test times that power by a smooth cutoff to
$|\xi_j|\le2\epsilon$, equal to one near zero. All derivatives up
to the required order tend uniformly to zero as $\epsilon\downarrow0$.
After inversion a high derivative in the corresponding physical
coordinate vanishes. For a subspace, using orthonormal coordinates
gives polynomial dependence in the normal variables. For a locally
square-integrable function this holds on almost every section by
Fubini applied to compactly supported tests, since distributions
with vanishing high derivatives are polynomials in those variables.

For the first $n$ rows in any fixed enumeration, the conditional
probabilities of the two signs of $f(X(e))$ given the tail tend
almost surely to $1/2$. This follows from reverse martingale convergence,
independence of the tail sigma field from every finite block, and oddness.
Thus for almost every array all sufficiently long prefixes have
nonconstant sign sections. On each such tail event the support
principle gives polynomial dependence on the perpendicular entries
of every higher-degree row in the prefix. By \eqref{eq:scale} and
the single-row argument of Section 4 this dependence is constant.
For a fixed row the union of these tail events over prefixes containing
it has full probability. We conclude that $R$ is independent of
that row's perpendicular entries in the sense of being measurable
in the remaining variables.

\sectiontitle{6. Consequences for Hermite tensors}

Set $C_j=\lim_l(T_lM_j)(e)$, using the same coset averages as
for $R_l$. The limit exists in finite dimension. In fact,
$(T_l M_j)(Ue)=U^{\otimes j}(T_lM_j)(e)$, so applying
$(U^\top)^{\otimes j}$ and integrating in $U$ gives convergence
from weak convergence on the sphere. Hence $(TM_j)(Ue)=U^{\otimes j}C_j$
almost everywhere. The tensor $C_j$ is symmetric in all its slots,
contraction of two slots gives $C_{j-2}$, and $C_1=e$.

Take a nonzero normalized Hermite coefficient $g_\alpha$ of $g$,
of odd grade $J=\sum_s a_s\alpha_s$. In the Gaussian array expansion
of $R$, project to degree $\alpha_s$ in each row $s$. The coefficient
tensor is
\begin{equation}\label{eq:tensor}
                  g_\alpha C_{kJ},
\end{equation}
grouping the slots into $\alpha_s$ copies of a block of size $b_s$
for each $s$. Indeed, the isometry of degree-$h$ Gaussian chaos with
symmetric tensors sends $u^{\otimes h}$ for a unit vector $u$ to the
normalized Hermite polynomial of $\ip{u}{Y}$. The generating function
gives the inner product $\ip{u}{v}^h$, and pure powers span these
spaces. Applied to $g(X(v))$ the tensor is
$g_\alpha\bigotimes_s(v^{\otimes b_s})^{\otimes\alpha_s}
 =g_\alpha v^{\otimes kJ}$. Average to obtain \eqref{eq:tensor}
for $R_l$ with its corresponding tensor and pass to the weak limit.

If $R$ ignores the perpendicular entries of any row used by $\alpha$,
its projection in that row uses only the scalar direction
$e^{\otimes b_s}$. Full symmetry in the $kJ$ slots therefore forces
$C_{kJ}$ to be a multiple of $e^{\otimes kJ}$. Contraction to $C_1$
makes the multiple one. Equivariance now gives $TM_{kJ}=M_{kJ}$,
which by maximality of $k$ forces $J=1$.

If $k>1$, every row has degree at least two. Section 5 then forces
$g$ to be a linear Gaussian form, impossible for an odd sign.
Consequently $k=1$. No row of grade greater than one can occur in
$g$, since its use would give $J>1$. Interchanging the two sides
gives the same conclusion for $f$. Discard all rows except the
grade-one rows, which we enumerate anew.

\sectiontitle{7. Separation of row directions}

Fix a prefix of $n$ of the remaining rows, viewed as an $n$-by-$d$
matrix with first column $x$ and remaining columns $z$. Work on a
tail section where all preceding conclusions apply. The cone $\cI$
now consists of matrices $(p,\omega)$ of rank at most one. Every
two-by-two minor is at most linear in $p$. Thus all these minors
annihilate both
\[
                        P=\cF(R^+),\qquad Q=\cF(R^-)
\]
by Lemma~\ref{lem:fourier}. In particular both are supported on
$\cI$. On a chart where a specified entry of $\omega$ is nonzero
they annihilate every compactly supported smooth test vanishing on
$\cI$. Indeed, using this entry as pivot the minors express each
coordinate outside its row and column as a smooth function of those
in its row and column. A test vanishing on the resulting graph is
locally a sum of its defining equations times smooth functions, by
integration along the normal coordinate segments. Local cutoffs and a
partition of unity give the assertion.

For a support point with $\omega\ne0$, the columns of $\omega$ span
a line in $\R^n$ which we call its row direction. The column $p$
also belongs to this line.

\begin{lemma}\label{lem:add}
For any two support points of $P$ and $Q$, respectively, with
nonzero perpendicular frequencies, their row directions coincide.
\end{lemma}

\begin{proof}
Suppose the lines are different. Choose small relatively compact
open neighborhoods $U,V$ of the two perpendicular frequencies.
On each choose one nonzero column, so that the two selected columns
stay uniformly separated in angle up to sign on $U\times V$.
Consider the addition map
\[
 A(p,\omega,p',\omega')=(p+p',\omega,\omega').
\]
Over these charts on the product of the two cones,
\begin{equation}\label{eq:proper}
                  |p|+|p'|\le C|p+p'|.
\end{equation}
In particular, the pushforward of $P\otimes Q$ under $A$ is defined
on tests with compact support in $\R^n\times U\times V$.
We show that this pushforward is zero.

For fixed $x$ and tail, the sign $f(X(e))$ is independent of $z$.
Equation \eqref{eq:R} therefore implies
\begin{equation}\label{eq:product}
                     R^+(x,z)R^-(x,w)=0
\end{equation}
almost everywhere with the same $x$ and separate variables $z,w$.
To justify Fourier transformation of the product, first multiply
$P,Q$ by $\chi(p/M),\chi(p'/M)$ with $\chi$ smooth, compactly
supported and equal to one near zero. The inverse transforms converge
to $R^\pm$ in a common polynomially weighted $L^2$ norm as $M\to\infty$.
Indeed, the norm is of the form
\[
  \|a\|_*^2=\int |a(x,z)|^2(1+|(x,z)|)^{-N}\,dx\,dz
\]
by the estimate in Section 5. Translations in $x$ are strongly
continuous by density and have operator norms growing at most
polynomially in the displacement. Convolution with the rescaled
Schwartz kernel of the cutoff is consequently an approximate identity.

The product map $(a,b)\mapsto a(x,z)b(x,w)$ is continuous from two
such spaces into tempered distributions. For any Schwartz test $\psi$,
a sufficiently large $L$ gives
\[
 |\psi(x,z,w)|\le C_\psi
 (1+|(x,z)|)^{-N/2}(1+|(x,w)|)^{-N/2}
 (1+|z|)^{-L}(1+|w|)^{-L}.
\]
Apply Cauchy--Schwarz on the triple space, grouping $a$ with the
extra $w$ weight and $b$ with the extra $z$ weight.

For the cutoff products the Fourier transform is the indicated
pushforward up to the nonzero normalization constant. To see this
for a given frequency test, insert smooth compact cutoffs also
in $\omega,\omega'$, equal to one near its two projected supports.
This does not change the pairing, since convolution in $z$ acts
only on the first factor and convolution in $w$ only on the second.
The preceding weighted bound justifies these separate convolutions
by approximation. With compact Fourier supports, Fourier inversion
on the tensor product gives the formula directly, as the exponential
factors combine by adding $p,p'$. By \eqref{eq:proper}, on the
support of $P\otimes Q$ over the compact test the first cutoffs
are identically one in a neighborhood for all sufficiently large $M$.
Passing to the limit and using \eqref{eq:product} proves the vanishing.

Finally $p,p'$ can be recovered smoothly from $s=p+p'$ on the
incident pairs. Write $L$ for the matrix whose columns are the two
chosen columns of $\omega,\omega'$. The vector
$(L^\top L)^{-1}L^\top s$ gives their two scalar coefficients.
Multiply each coefficient by its column to recover $p,p'$.
Substitute these recovered vectors in any compact smooth test on
the two charts. Multiply by a smooth cutoff in $s$ equal to one
near the sum image of its support. The result is a compact test in
$(s,\omega,\omega')$. Its pullback agrees with the original test on
the product cone. By \eqref{eq:proper} large cutoffs in $p,p'$ can
be inserted as needed. The difference pairs to zero with $P\otimes Q$
by the vanishing-test property, applied first to $Q$ for each fixed
point of the first cone, then to $P$. Thus $P\otimes Q$ vanishes on
the charts. This contradicts the existence of the two support points,
by testing on products of tests supported near them.
\end{proof}

\sectiontitle{8. A deterministic line}

Write $\mathcal T_n$ for the sigma field of all rows after $n$.
For each $m$, let $E_m^\pm$ be the event that the conditional variance
of $R^\pm$ in the perpendicular entries of the first $m$ rows is
positive, with every other variable held fixed. For some $m$ one
event has positive probability. Otherwise $R$ ignores every
perpendicular row, and Section 6 would make $g$ linear. Since
$g$ is odd and replacing $Y$ by $-Y$ interchanges $R^+$ and $R^-$,
both events have positive probability for this same $m$.

Almost surely, for all sufficiently large $n$, both
$\Pr(E_m^\pm\mid\mathcal T_n)$ are positive by reverse martingale
convergence and independence. On each such tail section, both
Fourier transforms have support points with $\omega\ne0$, up to a
null set of tails. Otherwise the support principle of Section 5
would give polynomial dependence on all perpendicular variables
in the prefix. The scaling argument would force constancy in each
row and hence zero conditional probability for the corresponding
event. Here the event that the spectrum is contained in $\omega=0$
belongs to $\mathcal T_n$, by testing on a countable dense set of
Fourier tests away from that plane.

Lemma~\ref{lem:add} now gives a common line $\ell_n\subset\R^n$
for all support points with $\omega\ne0$ on both sides. This line is
$\mathcal T_n$-measurable. For any open set of lines, membership
can be tested by whether the support meets the open set where some
nonzero column has direction in that set. Again countably many
tests suffice. Define $\ell_n$ arbitrarily on the exceptional event
where both spectra are not available.

\textbf{Compatibility of projections.}
For $r<n$ let $\pi_r$ be the coordinate projection to the first $r$
rows. On a length-$n$ section with both spectra present, almost
every further section at length $r$ has both perpendicular spectra
contained in the matrices with columns in $\pi_r\ell_n$.
Indeed, each direction on the first $r$ rows orthogonal to
$\pi_r\ell_n$ remains orthogonal to $\ell_n$ when extended by zeros.
In any perpendicular column a sufficiently high derivative in
this direction vanishes by the support principle. The equation
passes to almost every shorter section by testing in the first
$r$ rows and applying Fubini. Taking a finite basis gives the
claimed spectral containment. One can choose the basis measurably
by orthogonalizing projections of the coordinate vectors, dropping
zero vectors. Derivative orders are integers and the tests may
be taken from countable dense families, so these conclusions hold
simultaneously almost surely for all $r<n$.

For fixed $r\ge m$ the projection $\pi_r\ell_n$ is eventually
nonzero almost surely. If it were zero on a tail event where both
conditional probabilities are positive, the same polynomiality
and scaling argument would give constancy in the first $r$
perpendicular rows there. Moreover, along almost every array, for
all sufficiently large $n'>n$ the spectral containment just proved
gives $\ell_n=\pi_n\ell_{n'}$, since the shorter section has a
nonzero perpendicular frequency. Thus the projected lines at
length $r$ are eventually constant. The eventual value is measurable
in the completed tail sigma field, hence deterministic by the
zero-one law. Denote it by $L_r$. These lines are consistent under
projection, and the perpendicular spectra on almost every length-$r$
section have columns in $L_r$.

\textbf{Returning to Gaussian coordinates.}
For each $r\ge m$ choose an orthonormal basis of $L_r^\perp$.
After an orthogonal change of these $r$ rows, the support principle
and \eqref{eq:scale} show that $R$ ignores the perpendicular entries
in each of these directions. Such a change commutes with evaluation
at any site and with $\Gamma_U$. Thus the computation of Section 6
applies in the new coordinates, with the same change of variables
on the inputs of $g$. This is immediate for $R_l$ and passes to $R$
by weak convergence.

The spaces $L_r^\perp$, embedded by appending zeros, form an increasing
family. Their union has codimension one among finitely supported
sequences. Indeed, modulo this union all such sequences are multiples
of a fixed vector of $\R^m$ outside $L_m^\perp$, by consistency.
Hence its closure $W$ in $\ell^2$ has codimension at most one.

By Section 6 each Hermite coefficient of $g$ of degree at least
three involving one of these removed directions vanishes. Equivalently,
the corresponding symmetric tensor vanishes in each slot on their
span and, by continuity, on $W$. This tensor description extends from
finite coordinates by density and the Hermite isometry. Thus all
higher terms use only $W^\perp$. The linear term cannot have a nonzero
component in $W$, since that would add an independent unbounded Gaussian
to a function of the complementary coordinates, contrary to $|g|=1$.
There are no even terms. The space $W^\perp$ therefore has dimension
one, and $g$ is a function of a single standard Gaussian coordinate.

\sectiontitle{9. The one-dimensional contradiction}

Condition $f$ on that same coordinate. This leaves every $c_j$
unchanged, since $P_jg$ is measurable in the coordinate and
$c_j=\ip{f}{P_jg}$. In this way $H_c$ is an ordinary one-dimensional
Gaussian correlation of two real functions $a,b$ of modulus at most one.
For $|z|<1$ its analytic continuation is the integral of $a(u)b(v)$
against the kernel
\[
 \frac1{2\pi\sqrt{1-z^2}}
 \exp\left(-\frac{u^2-2zuv+v^2}{2(1-z^2)}\right).
\]
Use the square root positive at zero. In diagonal coordinates the
quadratic coefficients are proportional to $(1\pm z)^{-1}$ and have
positive real parts. The integral is analytic on the disk and agrees
with the series for real $z$. Along $z=it$, $0\le t\le1$, the
integrands have a common integrable Gaussian majorant. Absolute
summability gives continuity of the series at $i$ as well. Letting
$t\uparrow1$ and setting $u=\sqrt2 x$, $v=\sqrt2 y$ gives
\[
 \operatorname{Im}H_c(i)
 =\frac1{\pi\sqrt2}
 \int_{\R^2}a(\sqrt2 x)b(\sqrt2 y)
             e^{-(x^2+y^2)/2}\sin(xy)\,dx\,dy
 \le\kappa
\]
by \eqref{eq:gap}. This contradicts \eqref{eq:select} and proves
the theorem. \hfill$\square$

\end{document}